\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{url}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Projected columns and matched intervals in pallet loading},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\res}[2]{\langle #1\rangle_{#2}}
\newcommand{\opt}{\operatorname{Opt}}
\newcommand{\ind}[1]{[\,#1\,]}
\allowdisplaybreaks[2]
\title[Matched intervals in pallet loading]{Projected columns and\\ matched intervals in pallet loading}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}
\begin{abstract}
We give polynomial bit-time tests for several classes of packings of
congruent rectangles, allowing quarter turns. Let the reduced tile
lengths be \(a<b\). In the principal class the height has the form
\(\beta b+(\lfloor b/a\rfloor+k)a\), where \(2\le\beta<a\),
\(b\ge(\beta-1)a\) and \(1\le k\le\lfloor b/a\rfloor\).
We treat all sufficiently large widths if
\(12k\tau\ge a\beta\), with \(\tau\) the least positive residue
of \(zb\) modulo \(a\) for \(1\le z<\beta\). A finer test
uses the actual width. Even with no full column sample, an
integer projection produces a list of auxiliary intervals.
Matching their endpoints to those of the vertical tiles gives
a necessary condition. With at most two partially converted groups,
this condition suffices at large widths. We optimize
over a potentially exponential number of whole groups and
give direct access to the resulting grids. Without a width
threshold we also prove exact formulas using at most four grids.
Counting arcs of starting residues gives an obstruction invisible
to the matching alone, even with an unbounded number of groups.
The unrestricted complexity question remains open.
\end{abstract}
\maketitle

\section{Results}

Problem 55 of the Open Problems Project \cite{TOPP} asks for
the complexity of deciding whether \(n\) identical rectangles
of sides \(u,v\) fit in a rectangle of sides \(A,B\). The sides
must be parallel to the axes, each tile may be rotated by a
quarter turn, and interiors must be disjoint. The five inputs
are positive integers in binary. In particular a list with one
entry per tile need not have polynomial length. Membership in
\(\mathsf{NP}\) remains open \cite{Marenco}.

Write \(\mathcal L\) for the input length. Divide the lengths by
\(\gcd(u,v)\) and floor the resulting pallet lengths. This
does not change the answer. In a scaled packing one can floor
all lower coordinates, since every separating inequality has
integral offset. The converse follows by scaling back. Write
\(a\le b\) for the coprime tile lengths. Use half-open
rectangles with integral coordinates and index cells from zero.

One can also shorten each pallet side to the largest nonnegative
combination of \(a,b\) no greater than that side. Indeed, choose
one separating inequality for every pair. On each axis form the
acyclic graph with edges from the earlier tile to the later one
for inequalities on that axis. The weight of an edge is the
length of its earlier tile on that axis. Use as each lower
coordinate the maximum weight of a path ending at that tile,
allowing the empty path. This satisfies the chosen inequalities
and increases no coordinate. Every far edge now has coordinate
in the required semigroup. The two maximizations take polynomial
bit time by fixed-dimensional integer programming \cite{Lenstra}.

Call the resulting sides \(W,H\) in either order, and write
\(\opt(W,H)\) for the maximum count. We use
\(\res{x}{m}\) for the least nonnegative residue. Put
\[
 b=da+\lambda,\qquad 0<\lambda<a,\qquad
 \kappa=a-\lambda,\qquad r=\res Wa .
\]
Call a tile of width \(b\) horizontal and one of width \(a\)
vertical. Waste is the number of unoccupied cells.

\begin{theorem}\label{wall}
Let \(5\le a<b,\ z=\res{b^{-1}}a\) and \(2\le z\le a-2\).
Suppose
\[
 H=(d+1)a+\beta b,\quad 2\le\beta<a,\quad
 W=qb=ma+r,\qquad \beta r=a+1.
\]
Then
\[
          \opt(W,H)=q(d+1)+m\beta+\ind{z=\beta}.
\]
At most three rectangular grids suffice.
\end{theorem}

For example, with \(a=14,\ b=67,\ W=1139,\ H=271\) the
optimum is \(328\). Two grids give \(17\cdot5+81\cdot3\)
tiles. The next count would leave only \(67\) empty cells.
Section~\ref{one} explains why their distribution is impossible.
All lengths and both ratios \(W/b,H/b\) can grow exponentially
in \(\mathcal L\). Take
\[
 \beta=2t+1,\quad r=2t,\quad a=\beta r-1,\quad
 b=ta+(a+1)/2,\quad q=2r,\qquad t\ge1.
\]
Here \(z=2\), and \(t=1\) gives the optimum \(26\) for
\(5\times8\) tiles on a \(32\times34\) board.
The third grid in the theorem can be essential. For the same tiles
on \(48\times26\), the formula gives \(31\) tiles.
Two disjoint grids must be separated along at least one axis.
Putting \(g(x,y)=\max\{\fl{x/5}\fl{y/8},\fl{x/8}\fl{y/5}\}\),
the two finite maxima
\[
 \max_{0\le i\le48}(g(i,26)+g(48-i,26)),\qquad
 \max_{0\le j\le26}(g(48,j)+g(48,26-j))
\]
are both \(30\), by substitution at integer cuts.
An integer cut suffices since each grid has integral extent.

The main result concerns the regime
\begin{equation}\label{setup}
\begin{gathered}
4\le a<b,\quad 2\le\beta<a,\quad d\ge\beta-1,\quad
H=U+\beta b,\qquad U=\alpha a,\\
\alpha=d+k,\quad 1\le k\le d,\qquad
F_0=U-b=ka-\lambda,\quad 0<F_0<b .
\end{gathered}
\end{equation}
Here \(\alpha<b\), and \(\beta\) is the residue of \(Hb^{-1}\)
modulo \(a\). The representation is unique. Put
\[
 \nu_z=\res{zb}a,\quad
 \tau=\min_{1\le z<\beta}\nu_z,\quad
 v_0=\min(k,a\beta),\quad J=(8\beta+4)ab.
\]
For \(W\ge b\) put \(m=\fl{W/a}\). Use the following two
signs, with the two values of \(D\) adding to \(b\).
\begin{equation}\label{table}
\begin{array}{c|ccccc}
 & Q & D & F & \Delta & D_+\\ \hline
 + & \fl{W/b} & W-Qb & F_0 & D & D\\
 - & \fl{W/b}+1 & Qb-W & b-F_0 & -2D & 0
\end{array}
\end{equation}
For each row compute
\begin{equation}\label{row}
 e=\res{\beta r+\Delta}a,\qquad
 c=\frac{\beta r+\Delta-e}{a},\qquad
 N=Q\alpha+m\beta+c.
\end{equation}
Let \(N_0\) be the larger count and choose a maximizing row.

\begin{theorem}\label{main}
Assume \eqref{setup} and \(W\ge(4v_0+4)J\).
Then \(\opt(W,H)\) is \(N_0\) or \(N_0-1\).
There is a polynomial bit-time algorithm determining which
in each of the following cases.
\begin{enumerate}
\item The counts tie, \(e\ge\min(\lambda,\kappa)\), or
\((a-r)c\le k(D_++e)\).
\item \(e<3\tau\), or \(D=0\) and \(e=3\tau\).
\end{enumerate}
In particular all remainders are covered if
\begin{equation}\label{easy}
       3\tau\ge\min(\lambda,\kappa)
       \qquad\text{or}\qquad 12k\tau\ge a\beta .
\end{equation}
On these domains an optimum has an \(O(\mathcal L)\)-bit
certificate with polynomial bit-time verification and access
to each individual grid. A rejection of \(N_0\) by the necessary
tests also applies at widths \(W\ge b\) below the construction
threshold.
\end{theorem}

A grid is a rectangular array of equally oriented tiles. A
packing for a larger count certifies all smaller counts by
deletion. The first theorem needs only a list of grids.
The second uses arithmetic instructions, whose verification
does not visit the individual grids.

The width-period reduction \cite{Period} leaves a finite
problem with a bound depending on the numerical height.
The group exchanges of \cite[Section~21]{Uniform} give
an exact theorem in \eqref{setup} when \(\beta\lambda<a\)
and \(b\ge2\beta a\).
When \(\beta\lambda\ge a\), a small positive waste can allow
several vertical tiles to disappear from a column at very low
cost. A sample with no vacancies, the starting point of the
earlier walk argument, need not exist. The tests for equality
in \cite{Band,Order} concern unrounded products. The present
argument also treats positive rounding errors. Our projection
retains information about the order of the columns and reduces
the geometric question to a matching with signed distances.
The proof for two proper groups realizes them at opposite
walls. The four-grid family of Theorem~\ref{four} shows what
can go wrong with three groups, and with an unbounded number
of them.

\section{One sample of extra waste}\label{one}

\begin{proof}[Proof of Theorem~\ref{wall}]
Use \(q\) horizontal tiles in each of \(d+1\) rows of height
\(a\), and \(m\) vertical tiles in each of \(\beta\) bands of
height \(b\). This leaves \(r\beta b=(a+1)b\) cells. At most
one more tile fits. If \(z=\beta\), then \(r=\lambda\).
On the part of height \(\beta b\), use a column of
\(\fl{\beta b/a}\) horizontal tiles at the left and fill
the remaining width \(W-b\) with vertical tiles. This leaves
just \(b\) cells since \(\nu_\beta=1\).

Suppose \(z\ne\beta\) and the larger count is attained.
Let \(B_x,V_x,t_x\) be the numbers of horizontal tiles,
vertical tiles and empty cells in column \(x\). Thus
\[
      aB_x+bV_x+t_x=H=(\beta+1)b+\kappa .
\]
We have \(V_x\le\beta+1\). If \(t_x\le1\), then
\begin{equation}\label{onecell}
 V_x+zt_x=\beta,\qquad
 B_x=d+1+Lt_x,\qquad L=(zb-1)/a>d+1.
\end{equation}
Indeed the first identity holds modulo \(a\), and its left side
is nonnegative and strictly less than \(\beta+a\).
For the strict inequality use \(zb-1\ge2b-1>b+\kappa\).

First suppose every column has at most one empty cell.
There are exactly \(b\) columns with a vacancy. They form a
single run. To see this, let \(s\) be the first. A horizontal
tile in column \(x\) reaches column \(x+1\) or starts at
\(x+1-b\). Thus \(B_x\le B_{x+1}+B_{x+1-b}\), taking zero
outside the board. If \(s\le x<s+b-1\) and \(t_x=1\),
then \(B_{x+1-b}\le d+1\). By \eqref{onecell} we must have
\(t_{x+1}=1\). This proves the run assertion.

At a column record how many of its vertical tiles have left
coordinate zero modulo \(a\). At column zero all vertical
tiles are recorded. From column \(x-1\) to \(x\) only the
population with starting residue \(x\bmod a\) can change.
Thus the recorded population decreases by at most \(z\) in
total, counting also a possible deficit at column zero.
Indeed \(V_x\) has only the one run of deficit \(z\).
By \eqref{onecell}, \(z\le\beta\), hence \(z<\beta\).
Some recorded tile must reach the right wall. This contradicts
\(r>0\).

It remains to consider a column with at least two empty cells.
A \emph{sample} is the set of columns of one residue modulo
\(b\). Each sample has \(q\) columns and meets each horizontal
tile once. Its total waste is therefore constant modulo \(b\).
Since the grand total is \(b\), a sample is full, and all
vacancies occur in a single sample of residue \(i\).
The full sample fixes the number of horizontal tiles at
\(q(d+1)\) by \eqref{onecell}. There are \(m\beta+1\)
vertical tiles.

Each of the two residues \(r,r+1\) modulo \(a\) has \(m\)
columns and meets each vertical tile once. Thus each has a
column with \(V_x=\beta+1\), where \(B_x=0\) and
\(t_x=\kappa>0\). Such columns satisfy \(x\equiv i\bmod b\).
At any one of them let \(T_x\) be the total waste up to and
including \(x\). Count horizontal tiles starting at or before
\(x\). Each is met once on the columns of residue \(i\) through
\(x\), and once on those of residue \(i-1\bmod b\) through
\(x\), since no horizontal tile crosses column \(x\).
The first list has one more column when \(i=0\) and the same
size otherwise. Subtracting the two height sums gives
\[
                T_x\equiv H\ind{i=0}\pmod b .
\]
Two such columns would give strictly increasing values in
\([1,b]\) with the same residue. This is impossible.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.0110cm,y=0.0110cm,line join=round]
\fill[black!7] (0,0) rectangle (1139,70);
\fill[black!15] (0,70) rectangle (1134,271);
\draw[thin] (0,0) rectangle (1139,271);
\foreach \j in {1,...,16} {\draw[thin] (67*\j,0)--(67*\j,70);}
\foreach \j in {1,...,5} {\draw[thin] (0,14*\j)--(1139,14*\j);}
\foreach \j in {1,...,81} {\draw[thin] (14*\j,70)--(14*\j,271);}
\foreach \j in {1,2} {\draw[thin] (0,70+67*\j)--(1134,70+67*\j);}
\node[fill=white,inner sep=3pt,font=\small] at (565,170) {\(81\times3\)};
\node[fill=white,inner sep=2pt,font=\small] at (565,35) {\(17\times5\)};
\draw[<-] (1136,255)--(1099,310) node[anchor=east,font=\small] {width \(5\)};
\end{tikzpicture}
\caption{A packing of \(328\) tiles on \(1139\times271\).
The strip of width \(5\) leaves \(1005\) cells.
One more tile would require a different arrangement.}
\label{fig:wall}
\end{figure}

\section{The two counts and the exceptional case}\label{counts}

Return to \eqref{setup}. A column sample has \(Q\) occurrences
except on \(D\) \emph{special} residues. Write \(\chi_i\)
for their indicator. For the positive sign these are the
residues below \(D\) and they have an extra occurrence.
For the negative sign they are the last \(D\) residues and
they have one fewer occurrence. All other residues are ordinary.
For a packing let \(X\) be the total number of horizontal tiles,
\(K\) the waste, and \(K_i\) the total waste in sample \(i\).
Counting each horizontal tile once gives
\begin{equation}\label{modsample}
             K_i\equiv QU-aX+F\chi_i\pmod b .
\end{equation}
For \(\xi=\res{QU-aX}b\), the least representatives sum to
\(DF+b\xi\) if \(\xi+F<b\), and to
\((b-D)(b-F)+b(\xi+F-b)\) otherwise. Thus \(K\) is bounded
below by the smaller product. These products are the two
values of \(DF\). This is the residue bound at \(b\)
(cf.~\cite{Barnes,Uniform}).

A direct calculation in either row gives
\[
              WH-abN=DF+be.
\]
Thus \(N_0\) is the upper bound obtained by rounding the count
down for the smaller product. In particular each row formula
is meaningful even if its own product is the larger one.

Call the following the shift test for a row.
\begin{equation}\label{basic}
                 (a-r)c\le k(D_++e).
\end{equation}
It holds when \(c\le0\) or \(c\ge\beta\), since in the
latter case \((a-r)c\le ac-\beta r=\Delta-e\).
It also holds if \(D\ge\beta a\). For the positive sign
this follows at once for \(c<\beta\), and for the negative
sign \(c\le0\). Under \eqref{setup} a tie has at least one passing row, since
it requires \(c_{+}-c_{-}=\alpha\ge\beta\), whereas
two failures require both corrections in \((0,\beta)\).
Section~\ref{construction} will show that a passing row
attains \(N\) at sufficient width, as does a row with
\(e\ge\min(\lambda,\kappa)\).

For the necessity argument assume henceforth that the
maximizing row is unique, that \eqref{basic} fails and that
\(e<\min(\lambda,\kappa)\). Then
\begin{equation}\label{hard}
 0<c<\beta,\quad D<\beta a,\quad F_0+e<b,\quad D+F+e<b .
\end{equation}
The third inequality follows from \(k\le d\). For the last
one use \(DF+be<(b-D)(b-F)\), since the other rounded
count is strictly smaller. Suppose a packing attains \(N_0\).
It follows from \eqref{modsample} and \eqref{hard} that there
are nonnegative integers \(\mu,\delta_i\) with
\begin{equation}\label{charges}
           K_i=\mu+F\chi_i+b\delta_i,\qquad
           \mu+\sum_i\delta_i=e .
\end{equation}
Call a sample clean if \(\delta_i=0\). There is a clean
ordinary sample since \(b-D>e\).

On a clean ordinary sample, each column has \(t_x\le\mu\).
It cannot have \(V_x=\beta+1\), since this would cost at
least \(\kappa\) cells. Thus \(z_x=\beta-V_x\) lies in
\([0,\beta]\), and
\begin{equation}\label{packet}
               t_x=\nu_{z_x},\qquad \sum_x\nu_{z_x}=\mu ,
\end{equation}
where the sum is over this sample. We call each nonzero
\(z_x\) a packet of size \(z_x\), proper if \(z_x<\beta\),
whole if \(z_x=\beta\). A packet counts a deficit of vertical
tiles at one occurrence. Sections~\ref{projection} and \ref{matching} explain why
we can assign its units to distinct paths through a packing.

\section{A monotone projection}\label{projection}

Write \(i=\res xb,\ j=\fl{x/b}\) for a column \(x\).
Let \(h(x),T(x)\) be the prefix sums of \(\beta-V_y,t_y\)
on its sample through \(x\). Let \(P(x)\) count the horizontal
tiles starting at or before \(x\). Summing the height identities
along the sample gives
\begin{equation}\label{prefix}
          aP(x)=(j+1)U+bh(x)-T(x).
\end{equation}
Indeed a horizontal tile starting at or before \(x\) meets
exactly one of these columns. On every clean ordinary sample
\(h\) ends at the same integer \(Z\) given by
\[
                   aX=QU+bZ-\mu.
\]

Fix a clean ordinary residue \(i_0\) and put
\[
 T'(x)=T(x)+U\ind{i\ge i_0},\qquad
 R(x)=bh(x)-T'(x)=aP(x)-(j+1+\ind{i\ge i_0})U .
\]
For the virtual columns \(-b\le x<0\), use \(h=T=P=0\).
All \(R(x)\) are multiples of \(a\). At consecutive columns
\(R\) can decrease only on arrival at the residue \(i_0\),
and then by at most \(U\).

For an integer \(s\ge0\), set \(p=\fl{s/b},\ u=\res sb\).
Use the \(k\) disjoint intervals of integers
\begin{equation}\label{windows}
  [\,ja-\lambda,\ ja-\lambda+\mu\,],\qquad 1\le j\le k.
\end{equation}
All lie in \([0,b-1]\) by \eqref{hard}. Let \(\epsilon(u)\)
indicate membership in their union. Define
\begin{equation}\label{maps}
   Y(s)=p-\epsilon(u),\qquad
   \pi(s)=kp+\min\!\left(k,\fl{(u+\lambda)/a}\right),\qquad
   G(x)=h(x)-Y(T'(x)).
\end{equation}

\begin{lemma}\label{monotone}
The function \(G\) is nondecreasing in the physical column
order. It is zero for \(x<0\) in its domain and equals \(Z\)
at and beyond \(W-b\). At every column of every clean ordinary
sample, \(G(x)=h(x)\).
\end{lemma}
\begin{proof}
First regard \(G\) as a function of \(R\). Writing \(T'=pb+u\)
gives
\[
 R=(h-p)b-u,\qquad G=\ce{R/b}+\epsilon(u),
 \qquad u=b\ce{R/b}-R .
\]
This function is nondecreasing on multiples of \(a\). If the
ceiling increases, a possible loss of one in \(\epsilon\)
is harmless. With the ceiling fixed, \(u\) decreases by a
multiple of \(a\). If it was in an interval in \eqref{windows}
it remains in one, since subtracting \(a\) from any point in
the first interval gives a negative integer by \(\mu<\lambda\).

For \(0\le t\le\mu\) we have \(Y(t)=Y(U+t)=0\).
In fact \(t\) is below the first interval, and \(U+t=b+F_0+t\)
uses the last. This proves the claim on clean ordinary columns
and the virtual ones. On reaching \(i_0\) the new value of
\(R\) is \(bh-T-U\), with \(0\le T\le\mu\). Both this value and
that value plus \(U\) give \(G=h\). Thus the possible decrease
in \(R\) cannot decrease \(G\).

All horizontal tiles have started by \(W-b\).
At this column and subsequently, \(j+1+\ind{i\ge i_0}\)
is \(Q\) or \(Q+1\), by the location of \(i_0\) in
\eqref{table}. Consequently \(R=bZ-\mu\) or \(bZ-\mu-U\),
both of which give \(Z\).
\end{proof}

Insert \(G(x)-G(x-1)\) auxiliary intervals \([x,x+b)\)
at each \(0\le x<W\). These are intervals on the width axis,
without specified heights. They lie on the board and there
are \(Z\) of them. Include also the width intervals of all
vertical tiles. Write \(\beta+f_x\) for the multiplicity of
this combined list at column \(x\).

\begin{lemma}\label{payment}
The signed excess and the positive excess satisfy
\begin{equation}\label{budget}
 \sum_x f_x=\Delta-e+\mu,\qquad
 \sum_x(f_x)_+\le k(D_++e-\mu),
 \quad \text{where } t_+=\max(t,0).
\end{equation}
\end{lemma}
\begin{proof}
The auxiliary multiplicity at \(x\) is \(G(x)-G(x-b)\).
By the definition of \(h\),
\[
               f_x=Y(T'(x-b))-Y(T'(x)).
\]
For \(s\le s'\) we have
\begin{equation}\label{charge}
        (Y(s)-Y(s'))_+\le\pi(s')-\pi(s).
\end{equation}
Indeed \(\pi\) is nondecreasing. There is no drop of \(Y\)
between different quotients by \(b\). Within one quotient
a drop requires entry into an interval of \eqref{windows}
from outside the union, so \(\pi\) increases by at least one.

To telescope on each sample, the following values suffice,
with \(0\le t\le\mu\) and any integer \(p\) for which
the displayed argument is nonnegative.
\[
\begin{array}{c|cc}
 s&Y(s)&\pi(s)\\ \hline
 pb+t & p & kp\\
 (p+1)b+F_0+t & p & k(p+2)
\end{array}
\]
For residues below \(i_0\), \(T'\) starts at zero. Ordinary
samples end at \(b\delta_i+\mu\). Special samples here
are positive and end at \(b\delta_i+F_0+\mu\).
For residues at or above \(i_0\), the start is \(U\).
Ordinary samples end at \(U+b\delta_i+\mu\). Special samples
here are negative and end at \(b(2+\delta_i)+\mu\).
Thus \(Y\) starts at zero and ends at
\(\delta_i-\chi_i\) for the positive sign and
\(\delta_i+2\chi_i\) for the negative sign.
The increase in \(\pi\) is \(k\delta_i\) plus \(k\) only
on special samples of the positive sign. Summing proves
\eqref{budget} by \eqref{charges}.
\end{proof}

\section{Matching intervals}\label{matching}

\begin{theorem}\label{paths}
If \(N_0\) tiles fit in the exceptional case of Section~\ref{counts},
there is a clean ordinary sample with the following property.
One can assign each packet of size \(z\) in \eqref{packet} to
\(z\) distinct members of \(\{1,\ldots,\beta\}\). Let \(l_j\)
be the number of packets assigned to member \(j\). Put
\[
 r_j=\res{r-l_j b}a,\qquad
 S=\Delta-e+\mu,\qquad P_*=k(D_++e-\mu).
\]
Then some integers \(d_j\) satisfy
\begin{equation}\label{signed}
 d_j\equiv-r_j\pmod a,\qquad
 \sum_jd_j=S,\qquad \sum_j(d_j)_+\le P_* .
\end{equation}
The same matching works for every clean ordinary sample.
\end{theorem}

\begin{proof}
Orient all intervals of Lemma~\ref{payment} to the right.
Make two lists, retaining multiplicities. The first contains
all right ends and \(\beta\) sources at zero. The second
contains all left ends and \(\beta\) sinks at \(W\).
Order each list by coordinate, pair by rank, and direct the
matching edges from the first list to the second.
This gives \(\beta\) source-to-sink paths and possibly cycles.
Identical coordinates still represent distinct entries.

At a cut through the interior of column \(x\), the second
list has \(f_x\) more entries on the left than the first,
since every interval crossing the cut adds one and the
sources subtract \(\beta\). Rank matching therefore gives
exactly \((f_x)_+\) matching edges crossing backwards.
The total length of all backwards edges is at most \(P_*\).
At a clean ordinary column the two values of \(Y\) in
the proof of Lemma~\ref{payment} both vanish, including
at a virtual predecessor. Thus \(f_x=0\) there. Both lists
have equal prefix counts at that cut, so no matching edge
crosses in either direction.

On every clean ordinary sample the auxiliary
multiplicity is \(h(x)-h(x-b)=z_x\), by Lemma~\ref{monotone}.
Every auxiliary interval meets this sample exactly once.
At any of its columns no path can cross twice to the right
and no cycle can cross at all, as a backwards crossing would
then be needed. This gives the required assignment to paths.
Cycles contain only intervals of length \(a\).

For each path take the sum of its interval lengths minus \(W\).
Add all cycle interval lengths to the first such difference.
The resulting \(d_j\) have the required residues. They sum to
the total interval length minus \(\beta W\), namely \(\sum_xf_x\).
Their positive parts sum to at most the total backwards length,
by displacement along each path and cycle. Apply
Lemma~\ref{payment}.
\end{proof}

\begin{lemma}\label{price}
For residues \(r_j\in[0,a)\) and target \(S\), set
\[
 C=\frac{\sum_jr_j+S}{a}.
\]
If \(C\) is integral, the minimum positive sum for the first
two conditions of \eqref{signed} is
\begin{equation}\label{support}
 A=\max_{v\in\{0,a,r_1,\ldots,r_\beta\}}
      \left((a-v)C-\sum_j(r_j-v)_+\right).
\end{equation}
Otherwise there is no assignment.
\end{lemma}
\begin{proof}
Write \(d_j=ac_j-r_j\). For \(0\le v\le a\),
\((d_j)_+\ge(a-v)c_j-(r_j-v)_+\).
For \(0<C<\beta\) choose \(c_j=1\) for the \(C\) largest
residues and zero elsewhere. Equality holds in the sum at the
smallest chosen residue. For \(C\le0\) assign all the debt to
the first member, obtaining zero, the term at \(a\).
For \(C\ge\beta\) give one to each and the excess to the
first. This gives \(S\), the term at zero.
\end{proof}

The empty list gives \eqref{basic}, because
\(S\le P_*\) and \(C=c\). A list of packets has
\(\mu\equiv b\sum l_j\bmod a\), so integrality of \(C\)
is automatic.

\section{Building the packing}\label{construction}

We show how to use \eqref{signed} without knowing any of the
original tile coordinates. Suppose \(W\ge(4v_0+4)J\).
The basic geometric operation is the group exchange
of \cite[Section~21]{Uniform}. We give the details needed for
the more general boundary conditions here.

\subsection{The two ends}

Use \(\alpha\) horizontal rows of height \(a\) and \(\beta\)
vertical bands of height \(b\), in that order from the bottom.
Allow \(t\) whole packets and at most two proper packets of
sizes \(z,w\). Zero denotes an absent packet. Their possible
incidences on the paths of Theorem~\ref{paths} are determined,
up to permutation, by the overlap \(h\) of the two sets.
The constraints and multiplicities are
\begin{equation}\label{incidence}
\begin{gathered}
 \max(0,z+w-\beta)\le h\le\min(z,w),\\
 (\#\{j:l_j=t+i\})_{i=0}^2=
       (\beta-z-w+h,\ z+w-2h,\ h).
\end{gathered}
\end{equation}
Put \(\mu=t\nu_\beta+\nu_z+\nu_w\le e\).
On the left, replace the first \(tb\) units of all vertical
bands by \(t\) columns of horizontal tiles, each column with
\(\fl{\beta b/a}\) tiles. In the next \(b\) units of the first
\(z\) bands use another such column, of \(\fl{zb/a}\) tiles.
On the right use the last \(b\) units of bands numbered
\(z-h,\ldots,z-h+w-1\), numbering from zero, in the same
way. The two sets intersect in \(h\) bands.
The waste within these end regions is \(b\mu\).
If \(L_j,R_j\) count the left and right columns replacing
band \(j\), then \(l_j=L_j+R_j\).

We also allow a third case. Use no whole packets and three
proper packets of the same size \(z\), the first two on
identical sets of bands. Put two successive columns on the
left of those bands and one column on the right of a set of
the same size. The multiplicities of \(0,1,2,3\) for \(l_j\)
are now \(\beta-2z+h,z-h,z-h,h\).
With \(\mu=3\nu_z\le e\) all formulas for \(L_j,R_j\)
and the waste continue to hold.

\subsection{Scheduling the shifts}

The phase of a row or band is the horizontal coordinate of
a cut between tiles, modulo its tile width. The rows start
in phase zero. Band \(j\) starts at \(L_j b\) and must
finish at \(W-R_j b\). A move shifts a consecutive group
of \(s\) rows in a common phase by \(\delta\), with
\[
  |\delta|\le b,\qquad s\ge d+1\ \ (\delta>0),
  \qquad s\le d\ \ (\delta<0).
\]
Divide \(\delta\) into portions of the same sign, one for each
vertical band. A band receiving portion \(v\) changes its phase
by \(-v\).

To realize one portion, exchange the adjacent group and band.
For a suitable \(x\), their old ends and new starts are
\[
\begin{array}{c|cc}
 &\text{old end}&\text{new start}\\ \hline
 \text{group}&x+(-v)_+&x+v_+\\
 \text{band} &x+v_+&x+(-v)_+
\end{array}
\]
and the order is reversed. The intermediate strip of width
\(|v|\) has two bands for \(v>0\), or two groups for \(v<0\),
at opposite ends of the combined height. They fit by the
condition on \(s\). Coprimality allows the two old phases to
be prescribed in any \(ab\) consecutive choices of \(x\).
A zero exchange requires only a common cut.

All moves below have a prefix of rows in one phase and a
suffix in phase zero outside the selected group. Empty parts
are allowed. Pass the suffix up through all bands at zero shift,
then the selected group upwards with the assigned portions.
Return both, in reverse order, at zero shift. Reserve a frame
of length \(J\) per move, starting the first frame at \(ab\).
Inside a frame starting at \(s_0\), the four passes receive
\(4\beta\) successive intervals of width \(2ab\) starting at
\(s_0+2ab\), in order of execution. Choose \(x\) in the
first \(ab\) positions of its interval. At a frame boundary
use the prescribed phase representative starting at that
boundary for each run separately. The margins suffice for
each end and start above. The first runs extend back to the
left edges specified earlier, as \(L_jb\le ab\).
Reserve at least one final frame of slack for reaching the
right edges. This also covers right packets of width \(b\).

For \(1\le v\le k\) and \(0\le x\le b\) the following open
sequence advances \(d+v\) rows by \(x\). At steps
\(i=0,\ldots,v-1\) shift \(d+1\) rows starting at row \(i\)
by \(x\). Except at the last step return the upper \(d\) of
them by \(-x\). Thus the next group starts in phase zero.
The sum of shifts is \(x\), the positive sum \(vx\).
For a closed sequence additionally return the top \(v\) of
the advanced rows and then the bottom \(d\), each by \(-x\).
This restores every row, with total shift \(-x\) and unchanged
positive sum. Both returns are legal since \(v\le k\le d\).

Use \(v=v_0\) and begin with the closed sequence at \(x=e-\mu\).
For the positive sign follow it with the open sequence at
\(x=D\), leaving unused rows alone. For the negative sign
instead shift all \(\alpha\) rows by \(-D\) in two groups of
sizes \(d,k\), starting with the lower group. In total,
\begin{equation}\label{supply}
     \text{sum of shifts}=S,\qquad
     \text{positive sum}=v_0(D_++e-\mu).
\end{equation}
The number of moves is \(4v_0\) or \(2v_0+3\), respectively.

\begin{lemma}\label{realize}
For any of the lists described in this section, if
\eqref{signed} holds then the count \(N\) is attainable.
\end{lemma}
\begin{proof}
Choose \(d_j\) by Lemma~\ref{price}. Even with truncation
from \(k\) to \(v_0\) the positive sum in \eqref{supply}
suffices. For \(0<C<\beta\) the minimum is less than
\(a\beta\) and, if positive, the multiplier \(D_++e-\mu\)
must be at least one. For other \(C\) use \(S\le D_++e-\mu\).

Give band \(j\) portions of total \(d_j\). First assign its
positive or negative requirement. The surplus of each sign
is equal by \eqref{supply}. Send both surpluses to the first
band. For each sign distribute by intersecting consecutive
intervals of available amounts in move order with consecutive
intervals of required amounts in band order. This realizes
the stated divisions. The last band phases are correct by
\eqref{signed}.

Telescoping the lengths of the runs gives \(Q\) horizontal
tiles per original row, also for unused rows in the positive
case. Band \(j\) gives \((W-l_j b+d_j)/a\) vertical tiles.
The end regions contain \((b\sum l_j-\mu)/a\) horizontal
tiles. Adding the counts gives \(N\) by \eqref{row}.
The number of frames and the end margins fit in the stated
width.
\end{proof}

\begin{example}\label{overlap}
For \(W=233731,\ H=503,\ a=8,\ b=83\), one has
\(\beta=5,\ k=1,\ D=3,\ r=3,\ e=2\) in the positive row.
The shift test asks for \(10\le5\). A single packet of size
three still requires \(5\) positive units with only \(4\)
available. Use two packets of size three with one common band.
The five residues in band order are \(0,0,5,0,0\).
Give the common band the three positive units and the others
zero. This attains \(177058\).
\end{example}

\subsection{A full shift and the next lower count}

For use with slack, suppose there are no packets, the positive
sum is \(P\) and the signed sum \(S'\). A correction of
\(c'\) to the \(m\beta\) vertical tiles is possible whenever
\begin{equation}\label{slack}
        ac'\le\beta r+S',\qquad (a-r)c'\le P.
\end{equation}
Indeed choose the band amounts \(ac_j-r\) as in
Lemma~\ref{price} with \(\sum c_j=c'\). Their positive
sum is at most \(P\) by \eqref{slack} and \(S'\le P\).
Raise the total to \(S'\), first reducing debts and then
adding to the first band. The positive sum stays within \(P\).
Distribute the remaining cancelling amounts as before.
Extending each band as far as possible gives at least
\(m+c_j\) tiles on it.

Now suppose \eqref{basic} fails, so \(0<c<\beta\).
Omit the initial closed sequence, or perform it at zero,
and make one preliminary move. For \(e\ge\lambda\) shift
\(d\) rows by \(-b\), restoring their phase and adding \(d\)
horizontal tiles. Use \(S'=\Delta-b\) and \(c'=c-d\le0\).
The first inequality of \eqref{slack} has slack \(e-\lambda\).
For \(e\ge\kappa\) one can instead shift \(d+1\) rows by
\(b\), losing \(d+1\) horizontal tiles. Here
\(S'=\Delta+b,\ c'=c+d+1\ge\beta\).
The first slack is \(e-\kappa\), and
\((a-r)c'\le ac'-\beta r\le S'\le P\).
The remaining open sequence or two negative groups are
unchanged. The extra frame fits as well.
If \(e<\min(\lambda,\kappa)\), use \(e+a,c-1\)
instead of \(e,c\) with the preliminary shift \(-b\).
This attains \(N-1\). In particular \(N_0-1\) is always
available at sufficient width, by deletion if necessary.

\section{Searching over the packets}\label{search}

Call \(\nu_z\) the price of a packet of size \(z\).
In the exceptional case we test the following possibilities.
Each test requires \eqref{signed}.
\begin{enumerate}
\item Any number of whole packets, of total price at most \(e\).
\item Whole packets and one or two proper packets as in
\eqref{incidence}, with total price at most \(M=\min(e,3\tau)\).
\item If \(e\ge3\tau\), three copies of the proper packet with
price \(\tau\), the first two on the same bands.
\end{enumerate}
The third test is a one-variable problem in the overlap \(h\).
With fixed residues and multiplicities affine in the unknowns,
all the constraints in Lemma~\ref{price} are affine after
clearing the denominator \(a\). Zero multiplicities may be
kept in the calculation. If \(e<3\tau\), Theorem~\ref{paths}
ensures that the first two tests suffice.

We prove that these searches take polynomial bit time. The
issue is that the whole packet can be much cheaper than every
proper one. In particular the range of its multiplicity cannot
in general be scanned.

\subsection{Residues and their convex hull}

A residue constraint \(v=\res{jx+c}a\) has a linear description
using an integer quotient. We can therefore find the minimum
residue on an interval of integers, its location, and the
first or last location meeting a prescribed residue interval,
in polynomial bit time \cite{Lenstra}. Alternatively the number
of residues in \([L,U]\subseteq[0,a-1]\) is the sum of
\[
         \fl{(jx+c-L)/a}-\fl{(jx+c-U-1)/a}
\]
over the interval. Such floor sums can be evaluated by
Euclidean division. After taking out integer affine terms
write the sum as \(\sum_{x=0}^{n-1}\fl{(p x+q)/m}\),
\(0\le p,q<m\). For \(p>0\) transpose the count of pairs
\((x,y)\) with \(1\le y\le(px+q)/m\).
Equivalently, with \(pn+q=mh+s,\ 0\le s<m\), the new sum is
\(\sum_{j=0}^{h-1}\fl{(m j+s)/p}\).
Indeed for \(y=h-j\) the number of \(x\)'s is
\(n-\ce{(my-q)/p}\). The zero-slope sum is zero.
The moduli follow the Euclidean algorithm.

\begin{lemma}\label{hull}
A list of \(O(1+\log m)\) points containing all vertices of
the convex hull of
\[
    (x,\fl{(px+q)/m}),\qquad 0\le x\le n,\quad x\in\mathbb Z,
\]
can be computed in polynomial bit time. The same holds for
\((x,\res{px+q}m)\).
\end{lemma}
\begin{proof}
The residue graph is an affine image of the floor graph.
Follow the upper and lower hulls separately. Strip off affine
terms as above. If \(2p>m\), use
\[
 \fl{(px+q)/m}=x-\fl{((m-p)x+m-1-q)/m}
\]
and interchange upper and lower. Thus \(p\le m/2\).
Keep the two endpoints. If the graph is constant we are done.

The ordinates are now \(0,\ldots,H'\) without skips. The
left endpoint for height \(y\ge1\) is
\(x_y=\ce{(my-q)/p}\). The other endpoint for height \(y-1\)
is \(x_y-1\). Every further upper vertex comes from the
left endpoints, since a supporting objective maximizing the
ordinate plus a nonnegative multiple of the abscissa already
has a maximizer at the last endpoint. The exposed left
endpoints needed for the upper hull lie on the lower hull of
\((y,x_y)\). Likewise the lower vertices use the upper hull
of these points, followed by translation and interchange of
coordinates. Writing \(y=1+j\) again gives a floor graph, now
with modulus \(p\). Each side uses just one recursion with at
most half the modulus, adding at most two endpoints per level.
All graph sizes, coefficients and recovered coordinates have
polynomial bit length.
\end{proof}

For whole packets alone let \(\nu=\nu_\beta\),
\(0\le t\le\fl{e/\nu}\), and put
\[
 R=\res{r-tb}a,\qquad C_t=(\beta R+\Delta-e+t\nu)/a.
\]
By Lemma~\ref{price} the only possibly restrictive inequality
is \((a-R)C_t\le k(D_++e-t\nu)\).
Equivalently
\begin{equation}\label{whole}
  (a(k+1)-R)(C_t+k\beta)
       \le k\bigl(D_++\Delta+a\beta(k+1)\bigr).
\end{equation}
Both factors are positive on the hull of \((t,R)\). For
the second use \(c>0\), which gives \(C_t>-\beta\).
The logarithm of the product is concave, so a minimum is at
a hull vertex. Use Lemma~\ref{hull}.

\subsection{When there are few whole packets}

Suppose \(\tau\le2\nu\). For the second test \(t\le6\).
For fixed \(t\) replace \(r,e\) by \(R,e-t\nu\) and use
remaining price budget \(M-t\nu\). The possible signed totals
and positive bounds are unchanged under this substitution
when only the proper packets are still to be specified.
One proper packet \(z\) can be tested by integer programming
in two variables \(z,\fl{zb/a}\). Its two residues are fixed,
its price and both multiplicities affine.

For two proper packets, both prices are at least \(\tau\).
If one is \(2\tau\), the other must be \(\tau\), fixing both
sizes by modular inversion. Test their overlap directly.
Otherwise both prices lie in \([\tau,2\tau)\). The next
elementary fact also applies with a shorter price interval.

\begin{lemma}\label{progression}
The sizes in \([1,\beta-1]\) with prices in an interval of
diameter less than \(\tau\) form an arithmetic progression,
possibly empty. Along it the prices decrease arithmetically.
\end{lemma}
\begin{proof}
For two such sizes \(x<y\) the price must decrease, since
an increase gives a positive residue less than \(\tau\)
at \(y-x\). Prices cannot tie. Suppose there are at least
two sizes. Let \(p\) minimize the positive residue
\(\eta=\res{-pb}a\) for \(1\le p<\beta\).
Then \(\eta\le\nu_x-\nu_y<\tau\).
If \(p>y-x\), the positive size \(p-(y-x)\) has residue
\(\nu_x-\nu_y-\eta\) in \([0,\tau)\), impossible.
Hence \(x+p\le y\) and \(\nu_{x+p}=\nu_x-\eta\), still
in the interval. Apply this to each consecutive pair.
\end{proof}

Find the first and last sizes and the step by the residue
calculations above. Write the sizes as \(z_0+p i\) for
\(0\le i\le m_0\). For a fixed sum of the two indices,
the total size and price are fixed. By \eqref{incidence}
balancing the indices maximizes the permitted upper bound
on the overlap and leaves the lower bound unchanged.
Thus try indices \(i,i+\epsilon\), \(\epsilon=0,1\).
For each choice of \(\epsilon\) the counts, price and
overlap constraints are affine in \(i,h\). Apply
Lemma~\ref{price} and two-variable integer programming.

\subsection{When whole packets are cheap}

Now suppose \(\tau>2\nu\) and write \(\beta b=af+\nu\).
We have \(\gcd(f,\beta)=1\), since a common divisor greater
than one would divide \(\nu\) as well and give a cheaper
proper packet. Choose \(1\le z<\beta\) with \(fz\equiv1\bmod\beta\).
Then \(\nu_z\le(a+z\nu)/\beta\), so
\(\tau<a/\beta+\nu\) and \(\tau<2a/\beta\).
Every eligible proper packet \(z\) now satisfies
\[
            0<(\beta\nu_z-z\nu)/a<6.
\]
This integer is congruent to \(fz\) modulo \(\beta\).
Hence there are at most five candidates. Fix \(z,w\) among
them, allowing an absent second packet, and set
\[
 \mu_0=\nu_z+\nu_w,\quad
 0\le t\le t_{\max}=\fl{(M-\mu_0)/\nu},\qquad
 R_i=\res{R-ib}a\quad(0\le i\le2).
\]
Skip negative upper limits. We must optimize over both
the overlap \(h\) and \(t\).

\begin{lemma}\label{pooled}
For fixed \(R\) the minimum positive cost over the overlaps
is obtained by applying Lemma~\ref{price} to the following
list. Put \(l=\max(0,z+w-\beta)\), \(u=\min(z,w)\).
First take \(\beta-z-w+l,\ z+w-2u,\ l\) copies of
\(R_0,R_1,R_2\), respectively. For each of \(u-l\) further
pairs add
\begin{enumerate}
\item one \(R_0\) and one \(R_2\) if \(R_0+R_2=2R_1\),
\item a single residue \(\res{2R_1}a\) otherwise.
\end{enumerate}
The required signed total is still \(\Delta-e+\mu_0+t\nu\).
\end{lemma}
\begin{proof}
The \(u-l\) pairs can independently use \((R_1,R_1)\) or
\((R_0,R_2)\), increasing the overlap for each choice of
the latter. If the two sums agree, the latter is at least
as good for every signed amount on that pair. Indeed when
just one member receives a unit it can go to the larger
residue, and the costs for nonpositive or at least two units
agree by Lemma~\ref{price}.

Otherwise the sums differ by \(a\). Write the smaller one
as \(s\), where \(0\le s<a\). For a combined signed amount
\(d\equiv-s\bmod a\), the smallest possible positive cost
is \(d_+\). If \(d\le0\), use the smaller sum and assign
only nonpositive amounts. If \(d>0\), use the larger sum,
give both members a unit, and put any further units on one
of them. The first two units give \(2a-(s+a)=a-s\).
This realizes exactly the cost of a single residue \(s\).
\end{proof}

\begin{proposition}\label{fixed}
For fixed \(z,w\) the test over all \(t,h\) takes polynomial
bit time, with a successful pair of indices recovered in the
same bound.
\end{proposition}
\begin{proof}
Partition \(0\le R<a\) at the integer breakpoints
\[
  0,\quad \lambda,\quad \res{2\lambda}a,\quad
  \res{\lambda+\ce{a/2}}a,\quad a .
\]
Between consecutive breakpoints, including the left one, all
residues in Lemma~\ref{pooled} are affine and in a fixed order,
using larger slope first in ties. Indeed the additional
residue \(\res{2R-2\lambda}a\) wraps at the two indicated
breaks and meets \(\res{R-i\lambda}a\) only at
\(R\equiv(2-i)\lambda\bmod a\). The choice of case in the
lemma is constant too.

Write the ordered residues as \(v_i=s_iR+b_i\) with
multiplicities \(m_i\), largest first. The slopes are one
or two, with \(\sum m_i s_i=\beta\). Write \(C'\) for the
number of units in Lemma~\ref{price} on this new list. Then
\[
  aC'=\beta R+B_0+t\nu,\qquad
  B_0=\sum m_i b_i+\Delta-e+\mu_0,\qquad
  C'=\ce{(\beta R+B_0)/a}.
\]
The ceiling follows from integrality and \(0\le t\nu<a\).
Split the integer interval further when the ceiling passes
zero or a cumulative multiplicity. Thus \(C'\) is nondecreasing
with \(R\), and the part of the list in which the last unit
falls is fixed. Values outside the list, including its two
extremes, satisfy the price test automatically since
\(S\le P_*\).

On an interior part with last unit in group \(j\), the
quantity to be made nonpositive is
\begin{equation}\label{bilinear}
 \sum_{i<j}m_i(a-v_i)
  +\left(C'-\sum_{i<j}m_i\right)(a-v_j)
  -k(D_++e-\mu_0-t\nu).
\end{equation}
Replace \(t\nu\) by \(aC'-\beta R-B_0\).
This expression is affine in each of \(R,C'\) separately,
increasing in \(C'\), with mixed coefficient \(-s_j<0\).

Within the part, the only possible \(t\) at an integer
\(R\) is \(\res{(r-R)b^{-1}}a\), since \(t_{\max}<a\).
Find the least and greatest \(R\) giving \(t\le t_{\max}\).
If neither exists skip the part. On the interval between
them form the lower convex hull of \((R,t)\), temporarily
ignoring the upper limit on \(t\). All lower hull vertices
satisfy the limit because they lie on or below the chord
between the endpoints. At fixed \(R\) going down to the
hull decreases \(C'\) under its affine interpolation and
cannot increase \eqref{bilinear}. Along a hull segment the
interpolated \(C'\) is nondecreasing with \(R\) by the ceiling
formula at the endpoints. Hence \eqref{bilinear} is concave
on the segment. Its minimum occurs at a vertex.
Lemma~\ref{hull} supplies the candidates. At any candidate
recover \(h\) by the original affine inequalities
\eqref{incidence} and \eqref{support}. This proves the claim.
\end{proof}

\section{When order matters}\label{ordering}

The assignment to paths in Theorem~\ref{paths} alone can
admit lists that cannot come from a packing. We first give
an arc count, an explicit family and further ways of using order.
The following observation will be useful throughout.

\begin{lemma}\label{groups}
Suppose the clean ordinary prefix values \(h(x)\) are multiples
of \(z\) on all but at most \(L\) column residues, counting
all special or unclean residues among the exceptions. More
precisely, on each of at least \(b-L>0\) clean ordinary
residues, every prefix has this divisibility. Then the
auxiliary intervals in order of start split into groups
of \(z\) with each group's start coordinates spanning at most
\(L\).
\end{lemma}
\begin{proof}
The total \(Z\) is a multiple of \(z\). At every indicated
column the number already started is \(G(x)=h(x)\).
A group of \(z\) consecutive starts, taken from the beginning
of the ordered list in disjoint groups, cannot straddle the
cut after such a column. Between these cuts there are at most
\(L+1\) possible start positions, including at the walls.
\end{proof}

\subsection{Counting arcs in two directions}

We give a test that can exclude the upper count even if
the assignment in Theorem~\ref{paths} succeeds. It will
also give a sharp family at short widths. Here and for the
rest of the section we may omit \(d\ge\beta-1\) from
\eqref{setup}, provided we are working on a maximizing row
with \eqref{charges}, a clean ordinary sample and
\(e<\min(\lambda,\kappa)\). For example these hypotheses
hold for a packing of \(N_0\) tiles when \(D+F+e<b\)
and the error satisfies the given bound. Indeed
\(F_0+e<b\) still holds, and the proofs of
Lemmas~\ref{monotone} and \ref{payment} use only these
hypotheses.

Suppose \(0<r<a\), and that there is an \(x\in[1,\beta]\)
with \(\nu_x\le e\). Take \(z\) of least price
\(t=\nu_z\) on this range, including the whole size.
Suppose all pairs \((x,\nu_x)\) of price at most \(e\)
are on the ray through \((z,t)\). They are then integral
multiples of \((z,t)\). Indeed \(z\) and
\(J_1=(z\lambda-t)/a\) are coprime, since dividing by a
common divisor would give a smaller positive price.
On the ray \(xJ_1/z\) is an integer, proving the assertion.

\begin{proposition}\label{arc}
If \(N_0\) is attained on this row, there is an integer
\(0\le p\le\fl{e/t}\) satisfying the following test
for \emph{both} lines of the table. Put \(\delta=e-pt\)
and \(P_1=k(D_++\delta)\).
\[
\begin{array}{c|ccccc}
 & \ell&R&C&J'&P\\\hline
 1&\lambda&r&c&J_1&P_1\\
 2&\kappa&a-r&\beta-c&z-J_1&P_1-\Delta+\delta
\end{array}
\]
In each line put \(h=\fl{R/\ell},\ u=R-h\ell\). We need
\begin{equation}\label{tail}
                (a-R)(C-J'p)\le P .
\end{equation}
If \(h>0\) and \(D+\delta+u<\ell\), we also need
\begin{equation}\label{demand}
 pz \le z\fl{p/h}+(h-1)\beta+s(J'p-C)+P,\qquad
 s=h+\ce{(a-R-1)/\ell}.
\end{equation}
\end{proposition}
\begin{proof}
From \eqref{packet} we have \(\mu=pt,\ Z=pz\) for one
such \(p\). All clean ordinary prefix values are multiples
of \(z\), and at most \(D+\delta\) residues are special
or unclean. Lemma~\ref{groups} puts the starts into \(p\)
groups of \(z\), each spanning at most \(D+\delta\).

Each auxiliary interval starting at \(y\) meets each residue
modulo \(a\) at least \(d\) times, with an extra occurrence
on the cyclic arc of \(\lambda\) residues starting at \(y\).
Equivalently it meets each residue \(d+1\) times less one
occurrence on the arc of \(\kappa\) residues starting at
\(y-\kappa\). Every vertical tile meets every residue once.
By \eqref{prefix} the numbers of horizontal and vertical tiles
are respectively
\[
             Q\alpha+dZ+J_1p,\qquad m\beta+c-dZ-J_1p .
\]
Let \(E_i\) count arcs covering \(i\), using the extra
arcs on line 1 and the omitted arcs on line 2. On line 2
translate all residues by \(-r\), so the starts there are
\(y-\kappa-r\) modulo \(a\).
Define \(f'_i\) as the sum of \(f_x\) over columns of
residue \(i\) on line 1 and the sum of \(-f_x\) over
columns of residue \(i+r\) on line 2. Since the columns
of each original residue occur \(m+\ind{i<r}\) times,
\begin{equation}\label{raw}
           f'_i=C-J'p+E_i-\beta\ind{i<R},\qquad
           \sum_i(f'_i)_+\le P .
\end{equation}
The bound follows from \eqref{budget}, using both its
relations on line 2. Summing over \(i\ge R\) gives
\eqref{tail}.

Consider the \(h\) windows of possible arc starts
\[
              [j\ell,j\ell+u],\quad 0\le j<h .
\]
Fix one window. For the starts in \([0,R-\ell]\) outside
it, the two remaining runs have lengths \(j\ell\) and
\((h-1-j)\ell\). Partition them into blocks of \(\ell\)
consecutive starts. Every arc from a block covers the
block's right endpoint. This selects \(h-1\) points
below \(R\). For the other starts select \(R,R+\ell,\ldots\)
up to \(a-1\) and include \(a-1\) if missed. An arc
starting after \(R-\ell\) and before \(R\) covers \(R\).
An arc starting at or beyond \(R\) covers at least the
next selected point, including its start if selected.
There are \(s\) distinct selected points in all. By
\eqref{raw}, at most
\((h-1)\beta+s(J'p-C)+P\) arcs start outside the window.

Different windows are separated in cyclic distance by
at least \(\ell-u\), including across the cut at zero.
Thus a group meets at most one window. Some window meets
at most \(\fl{p/h}\) groups. This proves \eqref{demand}.
\end{proof}

These tests give a polynomial bit-time exclusion rule.
Find \(t\) by a residue minimum and \(z\) by inversion.
An affordable pair off the ray can be detected by two
integer feasibility tests in the variables \(x,y\), with
\(1\le x\le\beta,\ 0\le y\le\beta,\ 1\le v=\lambda x-ay\le e\)
and either \(zv-tx\ge1\) or \(tx-zv\ge1\).
Intersect the integer range of \(p\) with both linear
inequalities \eqref{tail}. Reject if empty. For either line
where the separation condition holds at the least remaining
\(p\), it holds throughout. We may reject if \eqref{demand}
fails throughout for that line. The right side minus the
left is affine plus \(z\fl{p/h}\). Its maximum is attained
at an endpoint or at the first or last multiple of \(h\)
in the range. Indeed a nonnegative affine slope makes the
function nondecreasing. Otherwise it decreases between
jumps and the values at jumps form an arithmetic progression.
This procedure can leave undecided cases.

\subsection{Four grids and a failed assignment}

Arrangements with four corner blocks occur in classical pallet
loading heuristics, for instance in the five-block search of
Martins and Dell \cite{Martins}. We determine parameters for
which four such blocks attain a proved optimum. On the negative
row let \(h=\fl{r/\lambda}\), \(u=r-h\lambda\),
\(v=\fl{(\beta-2)\lambda/a}\), and suppose
\(1\le h<Q,\ D\le h\lambda\). The following table gives
lower left corners and array sizes.
\begin{equation}\label{wind}
\begin{array}{c|rr|rr}
 &x&y&\text{columns}&\text{rows}\\\hline
 \text{horizontal}&0&0& Q-h &\alpha\\
 \text{vertical}&(Q-h)b&0&hd&2\\
 \text{horizontal}&W-hb&2b&h&(\beta-2)d+\alpha+v\\
 \text{vertical}&0&U&m-hd&\beta
\end{array}
\end{equation}
Indeed
\[
 0<(m-hd)a=W-hb-u\le W-hb\le(Q-h)b,\qquad
 hda\le hb-D,\qquad U<2b.
\]
For the strict lower bound use \(D+u\le r<a\).
The third grid has height at most \(H-2b\). This proves
containment and separation. The count is \(Q\alpha+m\beta+hv\).
In particular when \(c-1=hv\) and \(D+F+e<b\), an exclusion
by Proposition~\ref{arc} makes these four grids optimal.

\begin{theorem}\label{four}
Let \(h\ge2,\ z>h,\ h\mid z+1,\ g\ge1\), and put
\[
 p=hg+1,\qquad \beta=(pz+1)/h=gz+(z+1)/h .
\]
Let \(\lambda\) be even and \(0<pt<\lambda\) with
\(\gcd(t,\lambda)=1\). For \(d\ge1,\ j\ge0\) put
\[
 \begin{gathered}
 a=z\lambda-t,\quad b=da+\lambda,\quad
 Q=(a+2h+1)/2+aj,\quad W=Qb-\lambda/2,\\
 1\le k\le d,\quad kt<a-h\lambda,\qquad
 \alpha=d+k,\quad H=\alpha a+\beta b .
 \end{gathered}
\]
Then
\[
             \opt(W,H)=Q\alpha+\beta\fl{W/a}+p-1 .
\]
Four grids suffice, with no further bound on the width.
\end{theorem}
\begin{proof}
The tile sides are coprime and \(a\) is odd. We have
\(2\le\beta<a\), as \(\beta\le(g+1)z\) and
\(g+1<\lambda-t\). The congruence
\(2Q\equiv2h+1\bmod a\) gives \(r=h\lambda<a\).
On the negative row \(D=\lambda/2,\ c=p,\ e=pt\)
since \(\beta h=pz+1\). This row uniquely maximizes
the count, as
\[
          D+e<3\lambda/2<a-\lambda\le F_0 .
\]
Also \(e<\min(\lambda,\kappa)\).
The integer \(v\) in \eqref{wind} equals \(g\), since
\[
 0\le(\beta-2)\lambda-ga
       =((z+1)/h-2)\lambda+gt<a .
\]
Thus \(hv=p-1\) and the grids give the stated count.

Suppose \(N_0\) tiles fit. For \(1\le x\le\beta\)
write \(x=j'z+i,\ 0\le i<z\). Then \(j'\le g\) and
\(\nu_x=j't+i\lambda\), since \((g+1)t<\lambda\).
Hence the affordable pairs are all multiples of \((z,t)\).
Apply line 1 of Proposition~\ref{arc}, denoting the unknown
number of groups there by \(p'\). As \(J_1=1\), \eqref{tail}
becomes
\[
        (a-h\lambda)(p-p')\le kt(p-p').
\]
We must have \(p'=p\). Now \(P=0,\ u=0,\ D<\lambda\).
Each singleton window needs at least
\(pz-(h-1)\beta=\beta-1>gz\) starts. But
\(\fl{p/h}=g\), contradicting \eqref{demand}.
\end{proof}

The obstruction concerns positions. A signed assignment
alone could put \(h\) auxiliary intervals on each of
\(\beta-1\) paths and \(h-1\) on the remaining path.
Indeed repeat the list of \(\beta\) paths cyclically and
split the first \(pz\) entries into \(p\) packets of size
\(z\). No packet repeats a path. Their price is \(pt\),
and the signed amounts are zero on the first paths and
\(-\lambda\) on the last, satisfying \eqref{signed}.
For example, \(h=3,z=5,g=t=d=k=1,\lambda=6,j=0\)
gives \(186\) tiles of sides \(29,35\) in \(627\times303\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.060cm,y=.060cm, line join=round]
 \def\arr#1#2#3#4#5#6#7{%
  \begin{scope}[shift={(#1,#2)}]
   \fill[black!#7] (0,0) rectangle (#3*#5,#4*#6);
   \foreach \i in {0,...,#5} {\draw[thin] (\i*#3,0)--(\i*#3,#4*#6);}
   \foreach \i in {0,...,#6} {\draw[thin] (0,\i*#4)--(#3*#5,\i*#4);}
  \end{scope}}
 \arr{0}{0}{15}{11}{6}{2}{7}
 \arr{90}{0}{11}{15}{2}{2}{17}
 \arr{88}{30}{15}{11}{2}{6}{7}
 \arr{0}{22}{11}{15}{8}{5}{17}
 \draw (0,0) rectangle (118,97);
 \foreach \x/\y/\n in {45/11/12,101/15/4,103/63/12,44/59.5/40}
  {\node[fill=white,inner sep=2pt] at (\x,\y) {\(\n\)};}
 \node[below] at (59,-1) {\(118\)};
 \node[left] at (0,48.5) {\(97\)};
\end{tikzpicture}
\caption{Taking \(h=2,z=3,\lambda=4\) and \(g=t=d=k=1,j=0\) gives \(68\)
tiles of sides \(11,15\). A count of \(69\) would leave
\(61\) cells and would require four groups where only three
are available.}
\label{fig:four}
\end{figure}

\begin{corollary}\label{level}
Let \(h\ge2,\ g\ge1,\ h\mid z,\ z>h\), put \(p=hg+1\)
and \(\beta=pz/h\). Let \(0<pt<\lambda\) with
\(\gcd(\lambda,t)=1\) and put
\[
\begin{gathered}
 a=z\lambda-t,\quad b=da+\lambda,\quad
 1\le k\le d,\quad kt<a-h\lambda,\\
 Q=h+aj,\quad j\ge0,\quad W=Qb,\quad H=(d+k)a+\beta b .
\end{gathered}
\]
Then \(\opt(W,H)=Q(d+k)+\beta\fl{W/a}+p-1\).
At most three grids suffice.
\end{corollary}
\begin{proof}
We have \(z\ge2h,\ 2\le\beta<a\), \(r=h\lambda\).
On the positive row \(D=0,\ c=p,\ e=pt<\min(\lambda,\kappa)\),
and \(F_0+e<b\). As in Theorem~\ref{four}, writing a
packet size as \(j'z+i\) gives \(j'\le g\) and price
\(j't+i\lambda\). The first line of Proposition~\ref{arc}
forces \(p\) groups by \eqref{tail}. Each of \(h\) singleton
windows now needs at least \(pz-(h-1)\beta=\beta>gz\)
starts, contradicting \eqref{demand}.

For a general positive row with \(W=Qb\), set
\(h=\fl{r/\lambda}\) and \(v=\fl{\beta\lambda/a}\).
When \(1\le h\le Q\), use the following grids, omitting
one with zero columns.
\[
\begin{array}{c|rr|rr}
 &x&y&\text{columns}&\text{rows}\\\hline
 \text{horizontal}&0&0&Q&\alpha\\
 \text{horizontal}&0&U&h&\beta d+v\\
 \text{vertical}&hb&U&m-hd&\beta
\end{array}
\]
Indeed \(0\le(m-hd)a\le W-hb\) and
\((\beta d+v)a\le\beta b\). The total is
\(Q\alpha+m\beta+hv\). Here
\(0\le\beta\lambda-ga=(z/h)\lambda+gt<a\),
so \(v=g\) and \(hv=p-1\), as required.
\end{proof}

For example \(h=2,z=4,g=5,\lambda=18,t=k=j=1,d=23\)
gives \(39\,096\) tiles of sides \(71,1651\) in
\(120\,523\times38\,026\). In both this corollary and
Theorem~\ref{four}, \(h\), the number of groups and both
ratios \(W/b,H/b\) can grow exponentially in the bit length.
For example take \(g=h,\ z=2h\) in the corollary,
\(z=2h-1\) in the theorem, and in both cases take even \(h\),
\(\lambda=p+1,\ t=d=k=1,\ j=0\).

\subsection{Order at the first untested price}

Suppose the searches of Section~\ref{search} all fail and
\(e=3\tau\). If \(N_0\) fits, Theorem~\ref{paths} forces
\(\mu=e\). Each ordinary sample must contain exactly three identical
proper packets of price \(\tau\), and no other packets.
Write \(z\) for their size. In particular \(Z=3z\).
Set
\[
              P=kD_+,\qquad Q'=P-\Delta,\qquad
              \rho=\min(\lambda,\kappa).
\]
The total lengths of backwards and forwards matching
edges are at most \(P,Q'\), respectively. For the second
bound, subtract their lengths using \eqref{budget}.
The start of an auxiliary interval with \(i\) earlier
auxiliary intervals on its path has the form
\begin{equation}\label{phase}
                ib+ja+v,\qquad -P\le v\le Q',
\end{equation}
where \(j\) counts earlier vertical tiles on this path.
No cycle contains an auxiliary interval.

\begin{proposition}\label{three}
Under these hypotheses \(N_0\) is impossible if
\[
                        D+P+Q'<\rho .
\]
In particular this holds at \(D=0\).
\end{proposition}
\begin{proof}
Apply Lemma~\ref{groups} with \(L=D\). Two intervals
successive on a path start at least \(b-P\) apart. Thus
each of the three groups of \(z\) in physical order uses
distinct paths. In the middle group \(i\) in \eqref{phase}
is zero or one. It cannot take both values, since the
cyclic distance of \(0,b\) modulo \(a\) is \(\rho>L+P+Q'\).

If all values are zero, the first two groups use disjoint
sets. Combine them into one packet of size \(2z\le\beta\),
of price \(2\tau\). If all values are one, the first two
groups use the same paths. Both cases were tested, with
unchanged \(l_j\), in Section~\ref{search}.
\end{proof}

For a further test let \(n_j\) count paths using \(j\)
auxiliary intervals. Require
\begin{equation}\label{third}
  n_j\ge0,\quad
  \sum_{j=0}^3 n_j=\beta,\quad
  \sum_{j=0}^3 j n_j=3z,\qquad A\le P,
\end{equation}
where the multiplicities in \eqref{support} are \(n_j\)
at \(r_j'=\res{r-jb}a\). If \(n_2+n_3=z\), the multiplicities
are obtained by the doubled left packet. If \(n_2+n_3<z\)
and \(n_3=0\), then \(2z\le\beta\), since
\(n_1+n_2=3z-n_2\). Use sizes \(2z,z\) with overlap
\(n_2\). Thus neither possibility remains.

For the negative sign with \(2D<a\), the three groups
again use distinct paths within each group, now with \(L=D\).
There are no backwards edges, and every cycle would require
one. The total forwards gap is \(2D\), so a path with \(j\)
intervals has gap exactly \(r'_j\). If \(n_2+n_3>z\),
the middle group must contain both a path using just the
first and middle groups and a path using just the middle
and last. Otherwise all doubly used paths occur in one
common group, which has only \(z-n_3\) places left.
By \eqref{phase} these two paths require
\(D+r'_2\ge\rho\), since the individual deviations are
in \([0,r'_2]\). If \(n_2+n_3<z\) and \(n_3>0\),
the middle group contains both a triply used path and a
singly used one. This requires
\(D+\max(r'_1,r'_3)\ge\rho\).
These are necessary conditions only. With
\(n_0,n_1\) eliminated, the two remaining cases in
\eqref{third} are integer linear tests in \(n_2,n_3\).
Failure of both excludes \(N_0\).

\section{Separated starting residues}\label{separate}

We next give a domain allowing arbitrarily many proper
packets in the necessary condition. It is enough to search
whole packets there, in addition to the previous tests.

Choose \(z\) minimizing \(\nu_z/z\) over \(1\le z\le\beta\),
and take the primitive choice, so that
\[
             zb=ag+\gamma,\qquad \gamma=\nu_z,\qquad
             \gcd(z,g)=1.
\]
To find it, minimize the slope from the origin on the
residue graph, using Lemma~\ref{hull}. Divide a minimizer
and its quotient by their greatest common divisor, which
also divides the residue. Write \(T_0=3\tau\).

\begin{theorem}\label{separation}
In Theorem~\ref{main}, the polynomial bit-time decision also
holds when \(e\ge T_0\) and
\begin{equation}\label{far}
  ze<a,\qquad
  z\bigl(D+2(e-T_0)+2k(D_++e-T_0)-\Delta\bigr)+T_0<a .
\end{equation}
\end{theorem}
\begin{proof}
Suppose \(N_0\) fits but the earlier constructions fail.
Take the matching of Theorem~\ref{paths}. We must have
\(\mu\ge T_0\). For any packet size \(x\) on any clean
ordinary sample, \(z\nu_x-x\gamma\) is a nonnegative multiple
of \(a\) less than \(a\). It is zero. Hence \(z\mid x\)
by primitivity, and \(\nu_x=x\gamma/z\).
Thus \(Z\gamma=z\mu\), and all the clean ordinary
prefix counts \(G\) are multiples of \(z\).

Put \(\delta=e-\mu,\ P=k(D_++\delta),\ Q'=P-\Delta+\delta\).
Bound the total length of backward edges by \(P\) and forward
edges by \(Q'\) as before. From \eqref{far} it follows that
\begin{equation}\label{separated}
                    z(D+\delta+P+Q')+\mu<a,
\end{equation}
since the left side is nonincreasing with \(\mu\).
For \(|i|\le\mu/\gamma\) and \(z\nmid i\), the distance
of \(ib\) from the nearest multiple of \(a\) is at least
\((a-\mu)/z\). In fact for each integer \(v\),
\[
              z(ib-va)=a(ig-zv)+i\gamma
\]
with \(ig-zv\ne0\).

The number \(l_j\) of auxiliary intervals on any path is
at most \(\mu/\gamma\), by the assignment on a clean
ordinary sample. Apply Lemma~\ref{groups} with
\(L=D+\delta\). Within each group of \(z\) starts, the
numbers of earlier auxiliary intervals on the respective
paths agree modulo \(z\), by \eqref{phase} and
\eqref{separated}. Consequently for each residue modulo
\(z\) the total number of starts with that many earlier
intervals modulo \(z\) is a multiple of \(z\).

Comparing the path ends at \(W\) by the same distance
argument shows that \(l_j=l+zq_j\) with common \(0\le l<z\)
and \(q_j\ge0\). If \(l>0\), each path contributes one more
start with residue zero than with residue \(z-1\) in the
preceding count. Hence \(z\mid\beta\). In that case
\(\nu_\beta=\beta\gamma/z\), since reduction modulo \(a\)
could only decrease this value and a strict decrease would
contradict minimality.

Use just \(l\) whole packets. When \(l=0\) this means the
empty list. Their price is
\(\mu'=l\nu_\beta=\mu-\gamma\sum_jq_j\), also for \(l=0\).
Subtract \(q_j\gamma\) from \(d_j\). This gives the required
new residues and total, decreases no available positive
budget and increases no positive requirement. The whole
packet test must succeed, a contradiction.
\end{proof}

As an example, let \(s\ge4\), \(a=12s+1\),
\(\lambda=(a+1)/2,\ \beta=3,\ k=1,\ b=da+\lambda\)
with \(d\ge6\). Here \(z=2,\ \gamma=\tau=1\).
For \(D=0\) the condition in \eqref{far} holds for
\(3\le e\le s\). Each value of \(e\) occurs on arbitrarily
long strips since \(\gcd(3b,a)=1\).
The formal budget for packets of size two can grow linearly
with \(a\). The proof shows why such a list cannot improve
upon the whole packet test.

\subsection{A further numerical obstruction}

Here is an inexpensive test even when \eqref{far} fails.
Assume the list searches have failed, \(e\ge T_0\), and
put \(\theta=\min(\tau,\nu_\beta)\).
For \(v\in[0,a]\) define
\[
  L_v(r')=\min\{(a-v)r',v(a-r')\},\qquad
  C(v)=ak(D_++e)-(a-v)(\Delta-e).
\]
For each of the two functions
\(\eta(i)=T_0\) and \(\eta(i)=\beta i\gamma/z\)
a packing with \(N_0\) tiles requires
\begin{equation}\label{dual}
 C(v)\ge
 \min_{0\le i\le\fl{e/\theta}}
 \bigl(\beta L_v(\res{r-ib}a)+(ak+a-v)\eta(i)\bigr)
 \quad(0\le v\le a),
\end{equation}
with integer \(i\). Indeed multiplying the inequality at
\(v\) in Lemma~\ref{price} by \(a\) gives
\[
 C(v)\ge \sum_j L_v(r_j)+(ak+a-v)\mu .
\]
Use \(\mu\ge T_0\) or \(\mu\ge(\gamma/z)\sum_j l_j\)
and take the smallest summand after distribution. Each
\(l_j\le\fl{e/\theta}\).
For fixed \(v\) the function minimized in \eqref{dual}
is concave in the two coordinates \(i,\res{r-ib}a\).
It suffices to take the vertices in Lemma~\ref{hull}.
A violation exists precisely when the strict linear
inequalities making both terms of every minimum exceed
\(C(v)\) have a common \(v\in[0,a]\).

\section{Verification and scope}\label{verification}

\begin{proof}[Completion of Theorem~\ref{main}]
First try \eqref{basic} and the full shifts of
Section~\ref{construction} on all maximizing rows.
In the exceptional case use the list searches of
Section~\ref{search}. Each success gives \(N_0\).
If \(e<3\tau\), any packing at \(N_0\) gives at most
two proper packets by Theorem~\ref{paths}, so failure
excludes \(N_0\). For \(D=0,\ e=3\tau\) apply
Proposition~\ref{three}. The lower count is always attained.
For the second condition in \eqref{easy} use
\[
 (a-r)c\le\beta r(a-r)/a+D_+\le a\beta/4+D_+ .
\]
When \(e\ge3\tau\) this gives \eqref{basic}. The first
condition in \eqref{easy} follows directly from the two cases
of the theorem.

For a certificate one can record the normalized dimensions,
axis order, sign, rounding error, preliminary shift, number
of whole packets, two proper sizes, overlap, and a flag for
the doubled left group. The verifier may recompute all of
them by a fixed choice in the arithmetic tests, including
the normalized height representation and the width check.
One can also verify a proposed list by checking its ranges,
total price, \eqref{support}, count and required width.
The list length is bounded independently of the numerical
dimensions, and all these data have \(O(\mathcal L)\) bits.
All searches above have polynomial bit cost. Recomputing
the negative tests uses the same arithmetic. No verifier
has to visit each tile, row, band, frame or interval.

For direct access, for each move label the three horizontal
parts by prefix, selected rows and suffix. A moving part
has at most \(2\beta+1\) runs, the prefix just one. A
vertical band has at most five runs. Reserve also the
three end grids, returning an empty marker at any unused
slot. There is no need to count nonempty slots first.

The open and closed sequences have affine group indices and
prefix sums of positive and negative shifts on each parity,
apart from the last returns. The band requirements are constant
on a bounded number of index intervals by \eqref{incidence},
including the corresponding formula for three packets.
Break ties in sorting by band index. Selecting the largest
residues therefore splits a bounded number of intervals.
An extra amount on the first band or clipping a given total
debt in order, as in \eqref{slack}, preserves this property.
Thus one can compute both supply and demand prefixes by
arithmetic. The portion assigned up to any move or band is
the length of intersection with a prefix of the corresponding
interval. These computations give the incoming phases at each
specified exchange. Modular inversion then gives the first
permitted cut in its reserved interval. Two such cuts, or
an end condition, determine a run. Its elevation is the
sum of heights below it, obtained from the part sizes and
the number of bands passed. Two further indices locate any
tile of that grid. All indices and coordinates have polynomial
bit length.
\end{proof}

\subsection{Using the tests at smaller values of \texorpdfstring{\(d\)}{d}}

The hypothesis \(d\ge\beta-1\) in \eqref{setup} makes a
full shift available whenever it is needed for the lower
bound and ensures that one row passes the shift test in
a tie. The following extension separates the upper and lower
conclusions. Retain the other conditions in \eqref{setup}.

\begin{corollary}\label{smaller}
Let \(W\ge b\). Suppose every maximizing row satisfies
\(e<\min(\lambda,\kappa)\) and fails \eqref{basic}.
If \(N_0\) tiles fit, at least one maximizing row satisfies
the necessary tests of Sections~\ref{matching}, \ref{ordering}
and \ref{separate}. In particular, if \(e<3\tau\) on every
maximizing row, failure of all their searches gives
\(\opt(W,H)\le N_0-1\).

At the construction width of Theorem~\ref{main}, a successful
list still gives its stated count. For any row one can also
use \(c',e'\) equal to \(c,e\), or to \(c-1,e+a\) to
target one less tile. Each of the following conditions
suffices for that count.
\[
\begin{array}{cl}
 e'\le b & (a-r)c'\le k(D_++e'),\\
 0\le e'-\lambda<a & (a-r)(c'-d)\le v_0D_+,\\
 0\le e'-\kappa<a & (a-r)(c'+d+1)\le v_0D_++b .
\end{array}
\]
\end{corollary}
\begin{proof}
The residue calculation that gives \eqref{charges} is unchanged
for a unique maximizing row. In a tie the same calculation on
the positive row chooses the positive sign if its representatives
do not wrap, and the negative sign otherwise. In the latter
case the ordinary representative for the negative row is
\(\xi+F_0-b\), with the ordinary and special sets exchanged.
Write \(e_{\rm alt}\) for the error on the other row. Equality of
the two wastes gives \(b-D=F+e-e_{\rm alt}>e\), since
\(F\ge\min(\lambda,\kappa)\). Thus a clean ordinary sample
exists. The projection only uses \(F_0+e<b\) and the bounds
on \(\mu\), and the matching uses no further size condition.
The order and separation tests then apply on the chosen row.

The first sufficient condition uses the empty list with the
closed sequence at \(e'\). The cap on the number of moves
works by the same proof as in Lemma~\ref{realize}.
For the other conditions use the preliminary shift of
\(-b\) or \(b\), respectively. The first inequality
in \eqref{slack} follows from the left column, and the
second is exactly the inequality in the right column.
\end{proof}

In Lean 4 we have checked Theorem~\ref{wall}, including the
third grid and the reduction from the original scale.
We have also verified the case \(h=2,z=3,\lambda=4,g=t=k=1\)
of Theorem~\ref{four}. It covers all integers \(d\ge1\),
\(j\ge0\) and arbitrary real placements in the two orientations.
For \(b=11d+4\), \(W=(8+11j)b-2\), \(H=6b+7\), the exact count is
\(48d+20+jH\). The cases \(d=1,j=0\) and \(d=10,j=0\)
give \(68\) and \(500\), respectively.
The general matching, search and bit complexity arguments
are written proofs.

Outside the sufficient ranges a failed search for a list need
not exclude a packing. In particular, several proper packets
can require information on the order in which paths share
them. Theorem~\ref{four} shows why a count of incidences
alone cannot suffice. We have not proved that an arbitrary
feasible instance of Problem~55 has a short description, or
that recursive packings of polynomial description length
always attain the optimum.

\end{document}